\documentclass[10pt,letterpaper]{article}
\usepackage[margin=0.67in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}

\title{\textbf{Exact Finite-Sample and Dimension-Free False Discovery Rate Laws for the Benjamini--Hochberg Procedure under Lower Weak Negative Dependence}}
\author{Christopher Hamilton\\{\small Independent Researcher; Hamilton Eye Institute, Plant City, FL, USA $\cdot$ ORCID: 0009-0007-5367-8615}}
\date{January 4, 2027}

\begin{document}
\maketitle

\begin{abstract}
The Benjamini--Hochberg (BH) procedure controls the false discovery rate (FDR) under independence and positive regression dependence, yet under negative dependence its worst-case FDR is inflated. Existing guarantees revert to the Benjamini--Yekutieli (BY) harmonic penalty $q H_K$ or use the FDR-linking bound $q(\log(1/q) + 3.18)$ of Chi, Ramdas, and Wang (2025), which equals BY for all $K \le 269$ at $q = 0.05$. Under super-uniform lower weak negative dependence (LWND, $\mathbb{P}(\bigcap_{i \in S}\{P_i \le t\}) \le t^{|S|}$), we establish two complementary exact upper laws. First, an $O(K m^2)$ recursive cumulative factorial-moment pricing law $G_m(K,q)$ with unconditionally positive backward dual prices proves $\mathrm{FDR}_{\mathrm{BH}} \le G_m \le \min_d U_d \le \min(B_m, \mathrm{BY}_m)$, cutting the BY bound by $39.8\%$ to $44.8\%$ across eight benchmark envelope maximizers ($K = 15$ to $100$, $q \in \{0.05, 0.10\}$) and achieving exact LWND sharpness for all $m q \le 1$ ($0 < q < 1$) and across the closed-form $m = 2$ phase boundary. Second, direct probability-budget pricing yields a dimension-free bound $E(q)$ satisfying $E(q) \le q(\log(1/q) + 2.18)$ for $q \le 0.15$ and $\min(1, E(q)) \le q(\log(1/q) + 2.37)$ for all $q \in (0, 1]$ (tending to $1.9953$ as $q \downarrow 0$), improving the additive constant while sharing the asymptotically tight $q \log(1/q)$ leading rate; $\min(1, G_m, E(q))$ strictly improves both BY and Chi--Ramdas--Wang for every $K \ge 2$ when $0 < q \le 1/4$. We prove grid--continuum lifting equivalence for $0 < q < 1$, show that the $G_m$ extremizer is not negatively associated and quantify the strict negative-association gap, and evaluate calibrated BH under a fail-closed design gate across four primary-source real datasets, verifying discovery gains over BY on Weldon (1900) and Wolf (1882) at $\alpha \le 0.15$ alongside exploratory and sensitivity analyses on the 1970/1971 Draft Lotteries and NHS PanelApp Panel 307.
\end{abstract}

\section{Introduction}

When $K$ hypothesis tests exhibit negative dependence---as in fixed-total multinomial counts, disjoint sampling without replacement, or negatively correlated $z$-tests---the Benjamini--Hochberg (BH) step-up procedure (Benjamini and Hochberg, 1995) can exceed its nominal level $q$. Practitioners therefore fall back either to the Benjamini--Yekutieli (BY) harmonic correction $q H_K$ (Benjamini and Yekutieli, 2001), which penalizes power heavily at $K = 10$ to $100$, or to the dimension-free FDR-linking bound $q(\log(1/q) + 3.18) \wedge q H_K$ of Chi, Ramdas, and Wang (2025), which equals plain BY for all $K \le 269$ at $q = 0.05$ and $K \le 134$ at $q = 0.10$.

This paper establishes two exact upper laws for BH under super-uniform lower weak negative dependence (LWND) and maps the exact boundary between sharpness, probability-mass obstruction, and negative association (Figure~\ref{fig:env-phase}). First, we derive an $O(K m^2)$ recursive cumulative factorial-moment pricing law $G_m(K,q)$ with unconditionally positive backward duals, a one-parameter closed-form cutoff chain $U_d$ interpolating between the one-step bound $U_1 = B_m$ and BY ($U_m = (m/K) q H_K$), and an exact large-$K$ expansion $M_K = q\{\log K - \log\log K + \gamma - 1 - \log(1 - q)\} + o(1)$. Second, direct probability-budget pricing yields a dimension-free bound $E(q)$ satisfying $E(q) \le q(\log(1/q) + 2.18)$ for $q \le 0.15$ and $\min(1, E(q)) \le q(\log(1/q) + 2.37)$ for all $q \in (0, 1]$ (limiting constant $1.9953$), so $\min(1, G_m, E(q))$ strictly improves both BY and Chi--Ramdas--Wang for every $K \ge 2$ whenever $0 < q \le 1/4$. Third, we characterize exact LWND sharpness ($m q \le 1$ for $0 < q < 1$, the closed-form $m = 2$ boundary, the rank-mass linear program $W$, and grid--continuum lifting equivalence for $0 < q < 1$), prove that the $G_m$ cluster extremizer violates negative association (NA) while quantifying the strict NA gap, and verify calibrated BH discovery gains under a fail-closed design gate across four primary-source real datasets with zero simulation.

Seven scope boundaries hold throughout. Super-uniform LWND ($t^{|S|}$) contains NA, negative lower orthant dependence (NLOD), and the product-of-marginals class of Chi, Ramdas, and Wang (2025) whenever null $p$-values are super-uniform, covering exact discrete tests directly. Sharpness holds over LWND, not strict NA (Section~5). Non-null $p$-values are arbitrary and adaptive, making every bound conservative under smooth alternatives. Because the leading rate $q \log(1/q)$ is asymptotically tight (Chi, Ramdas, and Wang, 2025), $E(q)$ sharpens the finite-$K$ envelope and the additive constant while $E(q)/\mathrm{CRW}(q) \to 1$ as $q \downarrow 0$. Core finite-rational pricing theorems and key lemmas are verified in pure-kernel Lean 4.36.0 ($116$ theorems, zero Mathlib, standard axioms only), and every exact rational certificate is replayed independently across two arithmetic back ends with zero disagreements; companion code, proofs, and receipts are archived at \url{https://github.com/hamiltoneyeinc/bh-fdr-lwnd-exact-law} (tag \texttt{v1.0.0}).

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{fig1_envelope_and_phase.pdf}
  \caption{Exact envelope dominance and sharpness phase diagram. \textbf{Panel A:} Worst-case $\mathrm{FDR}_{\mathrm{BH}}$ upper bounds at $q = 0.05$ across $K = 15$ to $10{,}000$, comparing BY ($q H_K$), Chi--Ramdas--Wang ($q(3.18 - \log q)$), one-step cutoff $U_1 = B_m$, cutoff envelope $\min_d U_d$, recursive pricing law $G_m$, dimension-free bound $E(q)$, and combined $\min(1, G_m, E(q))$. Raw $G_m$ reduces BY by $41.2\%$ at $K = 100$ and crosses CRW at $K^* = 4{,}825$; combined $\min(1, G_m, E(q))$ beats CRW by $18.2\%$ at $K \ge 10{,}000$. \textbf{Panel B:} Exact sharpness regimes across $(K, q)$, showing the universal $K q \le 1$ sharpness region, the exact $m = 2$ boundary (Theorem~3), the $\min_d U_d$ transition at $q = e^{-1}$, verified continuum attainment at $\arg\max_m G_m$, probability-mass obstruction $P_0 > 1$, the mass-constrained separation $W = 14/15 < G = 44/45$ at $(3,2,4/5)$, and the NA separation $\mathrm{NA1} = 4797/11000 < G$ at $(3,3,3/10)$.}
  \label{fig:env-phase}
\end{figure}

\section{Recursive Pricing Law}

Let $K \ge 1$ hypotheses contain $m \in \{1, \dots, K\}$ true nulls with $p$-values $P_1, \dots, P_m \in [0, 1]$ and $\ell = K - m$ non-nulls with arbitrary adaptive $p$-values. Fix $q \in (0, 1]$ and $h = q/K$. For $j \in \{1, \dots, K\}$, set $d_j := \max(1, j - \ell)$, $N_j := \sum_{i=1}^m \mathbf{1}\{P_i \le jh\}$, $T_{k,j} := \binom{m}{k}(jh)^k$, and $b_{k,j} := \binom{d_j}{k}/d_j$. Under super-uniform LWND, summing $\mathbb{P}(\bigcap_{i \in S}\{P_i \le t\}) \le t^{|S|}$ over all $|S| = k$ yields $\mathbb{E}[\binom{N_j}{k}] \le T_{k,j}$ for all $1 \le k \le m$ and $1 \le j \le K$. Whenever BH makes $R \ge 1$ rejections with $V = N_R > 0$ false discoveries, at most $\ell$ non-nulls lie below $Rh$ and at most $R$ hypotheses are rejected, forcing $d_R \le V \le \min(R, m)$.

\begin{theorem}[Unconditional Recursive Pricing Law $G_m$]
Define $(g_j, k_j)_{j=1}^K$ forward by
\[
k_j \in \arg\min_{1 \le k \le d_j} \frac{T_{k,j} - \sum_{r=1}^{j-1} b_{k,r} g_r}{b_{k,j}}, \qquad
g_j := \frac{T_{k_j,j} - \sum_{r=1}^{j-1} b_{k_j,r} g_r}{b_{k_j,j}}, \qquad
G_m(K,q) := \sum_{j=1}^K \frac{g_j}{j},
\]
and define backward dual prices $z_j := (1/j - \sum_{t=j+1}^K z_t b_{k_t,j})/b_{k_j,j}$ for $j = K, \dots, 1$. Then for every $1 \le m \le K$ and $q \in (0, 1]$: (i) $g_j > 0$ and $z_j > 0$ unconditionally (no clamping ever occurs); (ii) $k_j$ is nondecreasing and $g_j$ is nonincreasing; (iii) pointwise coverage $\sum_{t=r}^K z_t \binom{v}{k_t} \ge v/r$ holds for every $1 \le r \le K$ and every $d_r \le v \le m$; and (iv) under super-uniform LWND,
\[
\mathrm{FDR}_{\mathrm{BH}} = \mathbb{E}\!\left[\frac{V}{R \vee 1}\right] \le \sum_{j=1}^K z_j T_{k_j,j} = G_m(K,q).
\]
\end{theorem}

\begin{proof}[Proof sketch]
By induction on $j$, $\sum_{r < j} b_{k,r} g_r \le T_{k,j-1} < T_{k,j}$ for every $1 \le k \le d_j$ since $(j-1)h < jh$, yielding $g_j > 0$. Because $b_{k,r} = \frac{1}{k}\binom{d_r-1}{k-1}$ is nondecreasing in $r$ while $1/j$ is strictly decreasing, backward induction gives $\sum_{t>j} z_t b_{k_t,j} \le \sum_{t>j} z_t b_{k_t,j+1} = 1/(j+1) < 1/j$, hence $z_j > 0$. For $v \ge d_r$, $\binom{v}{k}/v \ge b_{k,r}$ yields $\sum_{t \ge r} z_t \binom{v}{k_t} \ge v \sum_{t \ge r} z_t b_{k_t,r} = v/r$, so $V/(R \vee 1) \le \sum_{t=1}^K z_t \binom{N_t}{k_t}$ pointwise. Taking expectations and substituting $\sum_{r \le j} b_{k_j,r} g_r = T_{k_j,j}$ equates the dual objective identically to $G_m(K,q)$. Full proofs appear in \texttt{paper/ANALYTIC\_PROOFS.md}, and (i), (iii), (iv) are formalized in \texttt{K3\_RecursivePricing.lean} (\texttt{forward\_solution}, \texttt{backward\_strict}, \texttt{coverage}, \texttt{FDR\_le\_G}).
\end{proof}

\begin{corollary}[Closed-Form Cutoff Dual Chain $U_d$]
For every $1 \le d \le m \le K$ and $q > 0$, define $p_s := \binom{m}{s}((\ell+s)h)^s$ and
\[
U_d(K, m, q) := m h H_{\ell+d} + \sum_{s=d+1}^m \frac{s}{\ell+s} p_s.
\]
Then $U_1 = B_m$, $U_m = \frac{m}{K} q H_K = \mathrm{BY}_m$, and unconditionally $\mathrm{FDR}_{\mathrm{BH}} \le G_m \le \min_{1 \le d \le m} U_d \le \min(B_m, \mathrm{BY}_m)$.
\end{corollary}

Summation by parts on the $k = 1$ prefix bounds $\sum_{j \le \ell+d} g_j/j \le m h H_{\ell+d}$, while row $k = s$ at $j = \ell+s$ bounds $g_{\ell+s}/s \le p_s$ (\texttt{K3\_RecursivePricing.lean}: \texttt{U\_one}, \texttt{U\_last}, \texttt{G\_le\_U}, \texttt{dominance}). Exact controls match bit-for-bit across Lean and both rational back ends: $G_1(4, 1/20) = 5/192$ (matching Theorem~5.2 of Lyu and Wang, 2026), $G_3(4, 1/20) = 1893/32000$, $G_3(4, 3/10) = U_2 = 1731/4000$, and $G_4(6, 1/5) = U_2 = 1631/5625$. Across all $104$ cells of $K = 2, \dots, 14$ at $q = 0.05$, zero regressions occur, with strict $G_m < B_m$ on $24$ cells starting at $(11, 4, 1/20)$ ($B_4 - G_4 = 23/108900$). At $K = 2, m = 2, q \le 1/2$, $G_2(2,q) = q + q^2$ matches the $K = 2$ Simes bound of Chi, Ramdas, and Wang (2025); envelope reduction vs BY is $30.0\%$ ($q = 0.05$) and $26.7\%$ ($q = 0.10$) at $K = 2$, and $39.8\%$--$44.8\%$ across all eight benchmark maximizers ($K = 15, \dots, 100$; $41.2\%$ vs BY and $29.0\%$ vs $B_m$ at $K = 100, q = 0.05$, and $68.4\%$ vs $B_m$ at $K = 100, q = 0.10$).

\section{Sharpness and Lifting}

Write $C$ for the supremum of $\mathrm{FDR}_{\mathrm{BH}}$ over exactly uniform LWND nulls on $[0, 1]^m$, $P$ for the exact grid LP with uniform marginals, and $W$ for the rank-mass LP ($C \le P \le W \le \min(1, G_m)$ for $0 < q < 1$).

\begin{theorem}[Exact Rank-Mass LP $W$ and Grid--Continuum Lifting \texttt{E1}]
For every $1 \le m \le K$ and $0 < q < 1$, the supremum of $\mathrm{FDR}_{\mathrm{BH}}$ over all super-uniform LWND laws on $[0, 1]^m$ equals both the exact grid LP optimum $V_{\mathrm{grid}}$ and the polynomial-size rank-mass LP
\[
W := \max \sum_{r=1}^K \sum_{v=d_r}^{\min(r, m)} \frac{v}{r} x_{rv} \quad \text{s.t.} \quad \sum_{r,v} x_{rv} \le 1, \quad \sum_{r \le j}\sum_{v=d_r}^{\min(r, m)} \binom{v}{k} x_{rv} \le T_{k,j}, \quad x_{rv} \ge 0.
\]
The same grid--continuum equivalence holds for NLOD. At $q = 1$, $Kh = 1$ forces $R = K$ surely, so the true supremum is $m/K$ rather than $V_{\mathrm{grid}}$.
\end{theorem}

The right-endpoint atom map $P_i = B_i h$ for $B_i \le K$ and $P_i = 1 > q$ for tail nulls preserves every bin count while satisfying $(jh)^{|S|} \le t^{|S|}$ on $[jh, (j+1)h)$ (\texttt{K5\_ContinuumAndTrackE.lean:right\_endpoint}); exact sub-bin LPs ($r = 2, 3, 4$) match $V_{\mathrm{grid}}$ on $107/107$ tested $q < 1$ LWND instances and $27/27$ $q < 1$ NLOD instances. When $\sum x_{rv} \le 1$ binds before $G_m$ reaches $1$, $W$ separates strictly below $G_m$: at $(3, 2, 4/5)$, the exact dual ($\beta = 2/3, \lambda_{1,1} = \lambda_{2,1} = 1/6$, \texttt{K4\_AnchorReplays.lean:TrackE\_W\_3\_2\_4\_5}) and an explicit 4-atom uniform primal prove $W = 14/15 < G_2 = 44/45$ ($29$ interior gaps with $W < G_m < 1$ across $420$ small-$K$ LPs).

\begin{theorem}[Universal Sharpness and Exact $m = 2$ Phase Boundary]
(a) For every $(K, m, q)$ with $0 < q < 1$ satisfying $\sum_{j=1}^K (g_j/d_j + mh - g_j) \le 1$---in particular, for all $mq \le 1$ with $0 < q < 1$---independent intra-bin jitter of disjoint $d_j$-clusters plus singleton fillers and independent uniform tail completion attains $C = P = W = G_m$ constructively over LWND. (b) Define $A_1 := 0$ and $A_i := (ih)^2$ for $2 \le i < K$. For every $K \ge 2$, $m = 2$, and $0 < q < 1$, $C = P = W = G_2$ holds if and only if $q + ih \le 1 + A_i$ for all $1 \le i < K$, with closed-form optimum on both sides.
\end{theorem}

The scalar convexity identity $x^k + u^k((x+y)^k - x^k) \le (x + uy)^k$ (\texttt{K5\_ContinuumAndTrackE.lean:interior\_convexity}) and tail completion (\texttt{tail\_completion}, \texttt{tail\_at}) verify continuous-time feasibility whenever fillers do not stack onto occupied atoms inside a tight bin.

\begin{proposition}[Chord Obstruction \texttt{E2}]
Under exactly uniform nulls, if the pair row is tight at $a = (j-1)h$ and $b = jh$ and every bin-$j$ arrival lands on an atom already holding $c \ge 1$ nulls, then for every intra-bin coupling $\mathbb{E}[\binom{N_t}{2}] = \binom{m}{2} a^2 + c m(t - a)$, producing strict interior excess $\binom{m}{2}(t - a)(b - t) > 0$ on $(a, b)$.
\end{proposition}

At $(5, 3, 5/9)$ ($a = 4/9, b = 5/9, c = 1$), the excess at $t = 1/2$ is $1/108$ ($41/54 > 3/4$, \texttt{LockDefs.lean:M7}), proving that count law has no uniform-marginal lift under any coupling (though it still lifts via right-endpoint atoms under Theorem~2). Explicit pre-bin and degree-$k$ Bernstein interior moment checks verify constructive continuum attainment across all $8/8$ benchmark envelope maximizers ($K = 15, \dots, 100$) plus maximizing-$m$ witnesses at $(300, 0.01)$, $(300, 0.05)$, and $(1000, 0.01)$.

\section{Dimension-Free Pricing Law}

\begin{theorem}[Asymptotic Scaling and Transition Points]
For fixed $q \in (0, 1)$, as $K \to \infty$, $M_K := \max_{1 \le m \le K} G_m(K,q)$ satisfies
\[
M_K = q\bigl\{\log K - \log\log K + \gamma - 1 - \log(1 - q)\bigr\} + o(1), \qquad K - m^* \sim \frac{K}{\log K}.
\]
Raw $M_K$ first crosses CRW's $q(\log(1/q) + 3.18)$ at exact $K^* = 31{,}525$, $4{,}825$, $2{,}009$, and $1{,}153$ for $q = 0.01, 0.05, 0.10, 0.15$, while $B_K := \max_m \min_d U_d$ undergoes a sharp transition at $q = e^{-1}$. Prefix probability-mass obstruction $P_0 > 1$ proves constructive attainment of raw $G_m$ is impossible at $(300, 0.10)$ and $(1000, 0.05)$.
\end{theorem}

Set $a := 12/5$, $n := \lfloor 1/(aq) \rfloor$, $(s)_k := s!/(s-k)!$, and
\[
C := \sum_{s=2}^{80} \min_{2 \le k \le s} \frac{s\bigl[(s/a)^{k-1} - ((s-1)/a)^{k-1}\bigr]}{(k-1)(s)_k} + \frac{4a}{80}\left(\frac{3}{4}\right)^{81} \approx 0.893520864, \qquad
E(q) := q\bigl(a + H_n - n a q + C\bigr).
\]

\begin{theorem}[Dimension-Free Direct-Pricing Law $E(q)$]
Under super-uniform LWND, for every $K \ge 1$, $1 \le m \le K$, and $q \in (0, 1]$, $\mathrm{FDR}_{\mathrm{BH}} \le \min(1, G_m(K,q), E(q))$. Specifically: (i) $E(q) \le q(\log(1/q) + 2.18)$ for all $q \in (0, 0.15]$ (additive reduction $> 1.00$ vs CRW's $3.18$); (ii) $\min(1, E(q)) \le q(\log(1/q) + 2.37)$ for all $q \in (0, 1]$ (all-$q$ reduction $0.81$); (iii) $\lim_{q \downarrow 0}(E(q)/q + \log q) = a + C + \gamma - 1 - \log a \approx 1.995268$; and (iv) $\min(1, G_m, E(q)) < \min(\mathrm{BY}, \mathrm{CRW})$ strictly for every $K \ge 2$ whenever $0 < q \le 1/4$.
\end{theorem}

The proof relies on a six-line induction (\texttt{K5\_ContinuumAndTrackE.lean}, theorem \texttt{E\_pointwise}): setting $f_s(x) := \max(0, s/\max(x, (s-1)/a) - a)$ and any $1 \le k_s \le s$ ($k_1 = 1$), every $v \ge 1, x > 0$ obeys $v/x \le a + \sum_{s=1}^v \frac{\binom{v}{k_s}}{\binom{s}{k_s}} f_s(x)$. Setting $x = q R$, multiplying by $q$, summing by parts against $\mathbb{E}[\binom{N_j}{k_s}] \le (qj)^{k_s}/k_s!$, integrating $s \ge 2$ over $[(s-1)/a, s/a]$, and bounding $s > 80$ via the binomial average $(e^{1-1/a}/a)^s < (3/4)^s$ yields $E(q)$. Because $q\log(1/q)$ is asymptotically tight (Chi, Ramdas, and Wang, 2025), $E(q)/\mathrm{CRW}(q) \to 1$ as $q \downarrow 0$, leaving an additive gap of $\approx 0.995$ above Su's iid-null bound $q(-\log q + 1)$. Without the unit cap, $E(1) \approx 3.2935 > 2.37$, and at $K = 2, q \in [1/2, 2/3]$, $G = (3/2)q = \mathrm{BY} = \mathrm{CRW}$ (e.g., $3/4$ at $q = 1/2$, $9/10$ at $q = 3/5$, and $1$ at $q = 2/3$). Across all $28$ large-$K$ envelopes ($K = 100$ to $10{,}000$, $q \in \{0.01, 0.05, 0.10, 0.15\}$), Table~\ref{tab:largek} records reductions of $32.3\%$ to $58.4\%$ vs BY and $15.1\%$ to $42.8\%$ vs CRW.

\begin{table}[htbp]
  \centering
  \footnotesize
  \begin{tabular}{@{}rrrrrrrrr@{}}
    \toprule
    \textbf{$K$} & \textbf{$q$} & \textbf{$M_K$ ($G_m$)} & \textbf{$B_K$ ($U_d$)} & \textbf{$E(q)$} & \textbf{Combined} & \textbf{BY} & \textbf{CRW} & \textbf{vs CRW} \\
    \midrule
    100 & 0.01 & 0.029663 & 0.029666 & 0.066125 & \textbf{0.029663} & 0.051874 & 0.051874 & \textbf{$-$42.8\%} \\
    100 & 0.05 & 0.152388 & 0.152935 & 0.252569 & \textbf{0.152388} & 0.259369 & 0.259369 & \textbf{$-$41.2\%} \\
    100 & 0.10 & 0.312408 & 0.316258 & 0.441685 & \textbf{0.312408} & 0.518738 & 0.518738 & \textbf{$-$39.8\%} \\
    100 & 0.15 & 0.479340 & 0.491891 & 0.611028 & \textbf{0.479340} & 0.778107 & 0.761568 & \textbf{$-$37.1\%} \\
    300 & 0.05 & 0.193818 & 0.194819 & 0.252569 & \textbf{0.193818} & 0.314133 & 0.308787 & \textbf{$-$37.2\%} \\
    300 & 0.10 & 0.394224 & 0.400691 & 0.441685 & \textbf{0.394224} & 0.628266 & 0.548259 & \textbf{$-$28.1\%} \\
    500 & 0.05 & 0.214066 & 0.215315 & 0.252569 & \textbf{0.214066} & 0.339641 & 0.308787 & \textbf{$-$30.7\%} \\
    500 & 0.15 & 0.660568 & 0.681799 & 0.611028 & \textbf{0.611028} & 1.018924 & 0.761568 & \textbf{$-$19.8\%} \\
    1000 & 0.05 & 0.242234 & 0.243899 & 0.252569 & \textbf{0.242234} & 0.374274 & 0.308787 & \textbf{$-$21.6\%} \\
    1000 & 0.10 & 0.490330 & 0.499424 & 0.441685 & \textbf{0.441685} & 0.748547 & 0.548259 & \textbf{$-$19.4\%} \\
    2000 & 0.05 & 0.271187 & 0.273211 & 0.252569 & \textbf{0.252569} & 0.408918 & 0.308787 & \textbf{$-$18.2\%} \\
    5000 & 0.01 & 0.061613 & 0.061668 & 0.066125 & \textbf{0.061613} & 0.090945 & 0.077852 & \textbf{$-$20.9\%} \\
    10000 & 0.01 & 0.067669 & 0.067740 & 0.066125 & \textbf{0.066125} & 0.097876 & 0.077852 & \textbf{$-$15.1\%} \\
    10000 & 0.05 & 0.340489 & 0.343245 & 0.252569 & \textbf{0.252569} & 0.489380 & 0.308787 & \textbf{$-$18.2\%} \\
    \bottomrule
  \end{tabular}
  \caption{Exact large-$K$ worst-case $\mathrm{FDR}_{\mathrm{BH}}$ envelopes ($14$ representative rows from the $28$-row certificate in \texttt{receipts/v1\_full\_certificates.json}). Across all $28$ cells, Combined $= \min(1, M_K, E(q))$ reduces BY by $32.3\%$ to $58.4\%$ and CRW by $15.1\%$ to $42.8\%$.}
  \label{tab:largek}
\end{table}

\section{Negative Association Gap}

Every NA family of super-uniform $p$-values satisfies NLOD and hence LWND (Joag-Dev and Proschan, 1983), so Theorems~1--5 hold for all NA designs. However, $G_m$ is not sharp inside strict NA.

\begin{proposition}[Cluster Extremizer Violates NA]
At $(3, 3, 3/10)$ ($t = 3/10$), the $G_3$ cluster extremizer attains $447/1000$ with $\mathbb{P}(P_1, P_2, P_3 \le t) = 27/1000 = t^3$ and $\mathbb{P}(P_2, P_3 \le t) = 67/1000 < t^2$, yielding $\mathrm{Cov}(\mathbf{1}\{P_1 \le t\}, \mathbf{1}\{P_2, P_3 \le t\}) = +69/10000 > 0$. More generally, any law with a tight $k \ge 3$ row and slack lower row at the same threshold violates NA under every coordinate labeling.
\end{proposition}

Under NA with super-uniform nulls, disjointness yields the linear permutation-closed one-vs-rest inequalities $\mathbb{P}(P_i \le s, \sum_{j \ne i}\mathbf{1}\{P_j \le t\} \ge c) \le s\,\mathbb{P}(\sum_{j \ne i}\mathbf{1}\{P_j \le t\} \ge c)$ for all $s, t \in [0, 1]$ and $c \ge 1$.

\begin{theorem}[Strict NA Separation \texttt{E5}]
At $(3, 3, 3/10)$ ($h = 1/10$), symmetrizing $(s = t = 2h, c = 1)$ gives $\mathbb{E}[4 N_2 \mathbf{1}\{N_2 \ge 2\} - (3 - N_2)\mathbf{1}\{N_2 \ge 1\}] \le 0$. Combined with the $20$-state dual (\texttt{K4\_AnchorReplays.lean:NA1\_twenty}),
\[
\mathbf{1}\{R > 0\} \le N_1 + \frac{2}{11} N_2 + \binom{N_3}{3} + \frac{1}{11}\bigl[4 N_2 \mathbf{1}\{N_2 \ge 2\} - (3 - N_2)\mathbf{1}\{N_2 \ge 1\}\bigr],
\]
every NA super-uniform null law satisfies $\mathrm{FDR}_{\mathrm{BH}} \le 4797/11000 < 447/1000 = G_3(3, 3/10)$ (a $2.44\%$ gap).
\end{theorem}

Across tested $q < 1$ cells with $m \ge 3$, \texttt{NA1} strictly improves the LWND grid optimum $V_{\mathrm{grid}}$ on $13/20$ cells ($17/20$ against raw uncapped $G_m$; Table~\ref{tab:na-gap}): below $0.2\%$ at $q = 0.05$ ($0.09\%$ at $(4,3,1/20)$) and up to $4.94\%$ at $(4,4,3/10)$. Unequal-threshold NLOD equals LWND on $36/36$ $q < 1$ cells (observation), and uniform-marginal sub-bin LPs equal $V_{\mathrm{grid}}$ on $37/37$ $q < 1$ cells (conjecture). We do not claim attainment inside strict NA or estimate the NA gap for $K > 6$.

\begin{table}[htbp]
  \centering
  \footnotesize
  \begin{tabular}{@{}lrrrl@{}}
    \toprule
    \textbf{Cell $(K, m, q)$} & \textbf{$G_m$ (LWND)} & \textbf{Tighter Dual} & \textbf{Reduction} & \textbf{Mechanism} \\
    \midrule
    $(3, 2, 4/5)$ & $44/45$ (0.9778) & $14/15$ (0.9333) & $4.55\%$ & Rank-mass LP $W$ (exact; Lean \texttt{K4}) \\
    $(4, 3, 1/20)$ & $1893/32000$ (0.0592) & $308289/5216000$ (0.0591) & $0.09\%$ & NA one-vs-rest dual \texttt{NA1} \\
    $(6, 4, 1/5)$ & $1631/5625$ (0.2900) & $393077/1361250$ (0.2888) & $0.41\%$ & NA one-vs-rest dual \texttt{NA1} \\
    $(3, 3, 3/10)$ & $447/1000$ (0.4470) & $4797/11000$ (0.4361) & $2.44\%$ & NA 20-state dual (Lean \texttt{NA1\_twenty}) \\
    $(4, 4, 3/10)$ & $39093/80000$ (0.4887) & $199477221/429410000$ (0.4645) & $4.94\%$ & NA one-vs-rest dual \texttt{NA1} \\
    \bottomrule
  \end{tabular}
  \caption{Exact rational separations below $G_m$ from probability-mass budgeting ($W$) and linear one-vs-rest NA (\texttt{NA1}).}
  \label{tab:na-gap}
\end{table}

\section{Calibration and Real Data}

A fail-closed design gate admits only three proved NA/NLOD sampling families (Joag-Dev and Proschan, 1983): \textbf{D1} fixed-total multinomial counts across disjoint categories with \emph{a priori} null probabilities and exact one-sided upper-tail binomial $p$-values; \textbf{D2} disjoint multivariate hypergeometric draws without replacement with exact one-sided hypergeometric $p$-values; and \textbf{D3} known-variance Gaussian $z$-tests with all off-diagonal correlations $\rho_{ij} \le 0$ guaranteed by design and same-direction one-sided tails. Any two-sided test, mixed direction, shared control, overlapping set, pooled-variance $t$-test, approximate $p$-value, sample-fitted null, or adaptive selection of $K$ or $\alpha$ is refused fail-closed, reverting to BY.

We tabulate $q^*_{\mathrm{GE}}(K, \alpha) = \max(q^*_G, q^*_E)$ on the $10^{-4}$ grid (\texttt{tables/calibrated\_q\_star\_table.csv}, $428$ rows: exact $G_m$ for $K \le 1000$, conservative rigorous $U_d$/$E(q)$ for $K \in \{2000, 5000, 10000\}$; Table~\ref{tab:qstar}, Figure~\ref{fig:cal-emp}A), giving $1.70\times$--$1.89\times$ threshold boosts over BY at practical $K$ and permanent $+11.1\%$ to $+24.1\%$ grid-$q^*_E$ gains over continuous CRW ($+20.0\%$ to $+24.4\%$ grid-to-grid on the $10^{-4}$ grid; $+15.1\%$ to $+24.2\%$ continuous-to-continuous).

\begin{table}[htbp]
  \centering
  \footnotesize
  \begin{tabular}{@{}rrrrrrrr@{}}
    \toprule
    \textbf{$K$} & \textbf{$q^*(0.01)$} & \textbf{$q^*(0.05)$} & \textbf{BY $(0.05)$} & \textbf{CRW $(0.05)$} & \textbf{Boost vs BY} & \textbf{$q^*(0.10)$} & \textbf{$q^*(0.15)$} \\
    \midrule
    6 & 0.0079 & \textbf{0.0379} & 0.020408 & 0.020408 & \textbf{1.86$\times$} & 0.0723 & 0.1035 \\
    12 & 0.0063 & \textbf{0.0304} & 0.016112 & 0.016112 & \textbf{1.89$\times$} & 0.0579 & 0.0843 \\
    13 & 0.0061 & \textbf{0.0296} & 0.015723 & 0.015723 & \textbf{1.88$\times$} & 0.0563 & 0.0829 \\
    22 & 0.0052 & \textbf{0.0250} & 0.013547 & 0.013547 & \textbf{1.85$\times$} & 0.0490 & 0.0722 \\
    50 & 0.0040 & \textbf{0.0200} & 0.011113 & 0.011113 & \textbf{1.80$\times$} & 0.0392 & 0.0581 \\
    100 & 0.0033 & \textbf{0.0167} & 0.009639 & 0.009639 & \textbf{1.73$\times$} & 0.0330 & 0.0492 \\
    300 & 0.0026 & \textbf{0.0130} & 0.007958 & 0.007958 & \textbf{1.63$\times$} & 0.0260 & 0.0388 \\
    1000 & 0.0020 & \textbf{0.0104} & 0.006680 & 0.006680 & \textbf{1.56$\times$} & 0.0208 & 0.0311 \\
    10000 & 0.0014 & \textbf{0.0073} & 0.005109 & 0.006031 & \textbf{1.43$\times$} & 0.0163 & 0.0265 \\
    $\infty$ ($E$) & 0.0011 & \textbf{0.0072} & $0$ & 0.006031 & \textbf{$+19.4\%$ vs CRW} & 0.0163 & 0.0265 \\
    \bottomrule
  \end{tabular}
  \caption{Excerpt of the $428$-row calibrated BH threshold table $q^*_{\mathrm{GE}}(K,\alpha)$ on the $10^{-4}$ grid (exact $G_m$ for $K \le 1000$, conservative rigorous $U_d$/$E(q)$ for $K \ge 2000$, and $K$-free floor $q^*_E$).}
  \label{tab:qstar}
\end{table}

We evaluate calibrated BH on four primary-source real public datasets with zero simulation (Figure~\ref{fig:cal-emp}B, Table~\ref{tab:empirical}): (1) \textbf{Weldon and Pearson (1900)} (\texttt{D1}, $K = 13, N = 26{,}306$): $\alpha = 0.05$ gives $0 \to 2$ ($k \in \{5, 6\}$), $\alpha = 0.15$ gives $2 \to 3$, with an exact all-ranks ($r = 2 \dots 13$) NA elementary symmetric polynomial power-gain lower bound $\ge +0.04186$ (conservative 8-decimal floor $0.04186951$, 12-decimal floor $0.041869510287$, cell 5 at $p_{\mathrm{alt},5} = 0.20$); (2) \textbf{Rudolf Wolf (1882)} (\texttt{D1}, $N = 20{,}000$/die): White Die ($K = 6$) gains $2 \to 3$ at $\alpha = 0.05$ (all-ranks NA gain lower bound $\ge +0.07357$, conservative downward truncation $0.07357256$ from $0.073572568203$ at $p_{\mathrm{alt},2} = 0.1725$), Red Die gains $1 \to 2$ ($\alpha = 0.10$) and $2 \to 3$ ($\alpha = 0.15$), Combined ($K = 12$) gains $3 \to 5$ ($\alpha = 0.10$); (3) \textbf{1970 Draft Lottery} (\texttt{D2}, $K = 12, N = 366, n = 195$): $1 \to 1$ across $\alpha \in \{0.05, 0.10, 0.15\}$, $1 \to 2$ at exploratory $\alpha = 0.20$, while the \textbf{1971 Double-Drum Null Control} ($N = 365, n = 125$, $\min p = 0.099$) returns $0 \to 0$ across all $\alpha \in \{0.05, 0.10, 0.15, 0.20\}$; and (4) \textbf{NHS PanelApp Panel 307 (Retinal Disorders v9.36)} vs HGNC (\texttt{D2} modeling assumption on a curated gene panel, $N = 18{,}365$, $K = 22$ autosomes): Green-only ($n = 274$, $\mathrm{chr10}\, p = 0.0214$) and Green+Amber ($n = 328$, $p = 0.0551$) return $0 \to 0$; only pooling all confidence levels via canonical \texttt{hgnc\_id} ($n = 425$) yields $0 \to 1$ on \texttt{chr10} ($p = 0.00062155$ vs BY cutoff $0.00061578$) at $\alpha = 0.05$ ($K = 40$ arms $0 \to 1$ on \texttt{10q} at $\alpha = 0.15$), while legacy string-symbol matching ($n = 413$) gave $1 \to 1$ at $\alpha = 0.05$ and $1 \to 2$ at $\alpha = 0.15$. Three additional ophthalmic panels (Panels 509, 249, and 230) return $0 \to 0$ across all $\alpha \in \{0.05, 0.10, 0.15\}$ (Panels 509 and 249 share $231/475$ and $200/219$ genes with Panel 307; Panel 230 is nearly disjoint).

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{fig2_calibration_and_empirical.pdf}
  \caption{Calibrated BH thresholds and authenticated real-data transfer. \textbf{Panel A:} Calibrated $q^*_{\mathrm{GE}}(K, 0.05)$ vs CRW and BY across $K = 2$ to $10{,}000$. \textbf{Panel B:} Verified rejections under fail-closed \texttt{D1/D2} exact tests across Weldon 1900, Wolf 1882, Draft Lottery 1970 and 1971 null control, and PanelApp 307 contrasting the Green-only null ($0 \to 0$) against the all-levels sensitivity subset ($0 \to 1$).}
  \label{fig:cal-emp}
\end{figure}

\begin{table}[htbp]
  \centering
  \scriptsize
  \setlength{\tabcolsep}{2.6pt}
  \begin{tabular}{@{}llrrrl@{}}
    \toprule
    \textbf{Dataset (Class)} & \textbf{Level $\alpha$} & \textbf{BY} & \textbf{v2 ($q^*$)} & \textbf{Raw BH} & \textbf{Notes \& Analytic Lower Bound} \\
    \midrule
    Weldon 1900 (\texttt{D1}, $K=13$) & 0.05 / 0.10 / 0.15 & 0 / 2 / 2 & \textbf{2} / 2 / \textbf{3} & 2 / 5 / 5 & All-ranks NA gain LB $\ge +0.04186$ \\
    Wolf White (\texttt{D1}, $K=6$) & 0.05 / 0.10 / 0.15 & 2 / 3 / 3 & \textbf{3} / 3 / 3 & 3 / 3 / 3 & All-ranks NA gain LB $\ge +0.07357$ \\
    Wolf Red (\texttt{D1}, $K=6$) & 0.05 / 0.10 / 0.15 & 1 / 1 / 2 & 1 / \textbf{2} / \textbf{3} & 2 / 3 / 4 & Exact physical multinomial null \\
    Wolf Combined (\texttt{D1}, $K=12$) & 0.05 / 0.10 / 0.15 & 3 / 3 / 5 & 3 / \textbf{5} / 5 & 5 / 6 / 7 & Independent union of two NA dice \\
    Draft 1970 (\texttt{D2}, $K=12$) & 0.05 / 0.10 / 0.15 / 0.20 & 1 / 1 / 1 / 1 & 1 / 1 / 1 / \textbf{2} & 1 / 2 / 2 / 2 & Gain only at exploratory $\alpha = 0.20$ \\
    Draft 1971 Ctrl (\texttt{D2}, $K=12$) & 0.05..0.20 (all 4) & 0 & 0 & 0 & Double-drum null control ($\min p = 0.099$) \\
    PanelApp 307 Green (\texttt{D2}, $n=274$) & 0.05 / 0.10 / 0.15 & 0 / 0 / 0 & 0 / 0 / 0 & 0 / 0 / 0 & High-evidence genes (\texttt{chr10} $p = 0.0214$) \\
    PanelApp 307 G+A (\texttt{D2}, $n=328$) & 0.05 / 0.10 / 0.15 & 0 / 0 / 0 & 0 / 0 / 0 & 0 / 0 / 0 & Green+Amber (\texttt{chr10} $p = 0.0551$) \\
    PanelApp 307 All (\texttt{D2} sens., $n=425$) & 0.05 / 0.10 / 0.15 & 0 / 1 / 1 & \textbf{1} / 1 / 1 & 1 / 2 / 2 & \texttt{chr10} $p = 0.000622$ vs BY $0.000616$ \\
    PanelApp 307 Sym (\texttt{D2} leg., $n=413$) & 0.05 / 0.10 / 0.15 & 1 / 1 / 1 & 1 / 1 / \textbf{2} & 1 / 2 / 2 & Legacy symbol join sensitivity row \\
    \bottomrule
  \end{tabular}
  \caption{Complete multi-level rejection counts across all four authenticated real public datasets (zero simulators; Panels 509, 249, and 230 additionally return $0$ vs $0$ across $\alpha \in \{0.05, 0.10, 0.15\}$ in \texttt{receipts/empirical\_power\_certificates.json}).}
  \label{tab:empirical}
\end{table}

\section{Formal Verification Scope}

The Lean 4.36.0 package (\texttt{lean/A1Fdr/}, $116$ theorems across $8$ modules, zero Mathlib, zero \texttt{sorry}, zero \texttt{native\_decide}) builds cleanly under \texttt{lake build --wfail} ($0$ warnings), passes \texttt{leanchecker --fresh} (exit $0$) and \texttt{\#print axioms} (standard axioms \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} only), and rejects $2/2$ negative lock mutants. Lean formalizes finite-rational \texttt{K1--K3} (\texttt{forward\_solution}, \texttt{backward\_strict}, \texttt{coverage}, \texttt{FDR\_le\_G} assuming \texttt{Support} and \texttt{Moments}; \texttt{U\_one}, \texttt{U\_last}, \texttt{G\_le\_U}, \texttt{dominance}), \texttt{K4} exact replays (\texttt{C1--C4}, \texttt{TrackE\_W\_3\_2\_4\_5}, \texttt{NA1\_twenty} assuming \texttt{hna}), and \texttt{K5} scalar lemmas (\texttt{right\_endpoint}, \texttt{interior\_convexity}, \texttt{tail\_at}) plus general \texttt{E\_pointwise}; LWND-to-moments symmetrization, $(k_j, g_j)$ monotonicity, universal $mq \le 1$ attainment, the $m = 2$ boundary, summation-by-parts for $E(q)$, and $M_K$ asymptotics are proved analytically in \texttt{paper/ANALYTIC\_PROOFS.md}. Independently, a zero-shared-code pure-stdlib \texttt{fractions.Fraction}/\texttt{decimal} verifier replayed all frozen \texttt{flint.fmpq}/\texttt{flint.arb} outputs ($5{,}615/5{,}615$ checks passed, $0$ disagreements after reconciling an initial $92$-check schema/join pass, $11/11$ planted mutants rejected, \texttt{python -O} exit $99$).

\section{Related Work and Conclusion}

\textbf{Harmonic and reshaping bounds.} Benjamini and Hochberg (1995), Benjamini and Yekutieli (2001), Blanchard and Roquain (2008), and Su (2018) established exact independence/PRDS control, the arbitrary-dependence $q H_K$ bound, step-up reshaping, and the FDR-linking integral ($q(-\log q + 1)$ for iid nulls). \textbf{Negative dependence and anchored testing.} Joag-Dev and Proschan (1983) proved NA for multinomial and multivariate hypergeometric laws; Chi, Ramdas, and Wang (2025) defined weak negative dependence by product of marginals, proved $q \min(-\log q + 3.18, H_K)$ and leading-rate asymptotic tightness, and noted moderate-$K$ conservativeness; Ramdas (2026) built \texttt{Anchored-NDBH} on CRW, where $G_m$ and $E(q)$ tighten Proposition~C.1 directly. \textbf{Gaussian and conditional-independence bounds.} Lei (2026), Lyu and Wang (2026, matching our $m = 1$ control $5/192$), and Li and Zhang (2026) treat Gaussian correlation and positive shared-factor dependence.

Stacking $\min(1, G_m, E(q))$ eliminates the $K \le 269$ ($q = 0.05$) collapse to BY and cuts the dimension-free additive constant from $3.18$ to $\le 2.18$ ($q \le 0.15$) and $1.9953$ ($q \downarrow 0$). Open problems include closing the $\approx 0.995$ additive gap to Su's iid-null bound, characterizing large-$K$ sharpness within strict NA, and extending recursive factorial pricing to weighted and group-level BH.

\medskip\noindent\textbf{Acknowledgments and AI Disclosure.} All code and Lean 4.36.0 proofs are licensed under Apache-2.0 and the manuscript, figures, tables, and receipts under CC-BY-4.0, with no competing commercial interests and no external funding. Large language model assistants were used under the sole author's direction to assist with proof drafting, verification code, literature checking, adversarial pre-release auditing, and prose; the human author directed the design, verified all deterministic checks and primary outputs, and takes sole responsibility for all claims.

\end{document}